\documentclass[11pt]{article}
\usepackage[margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Reducedness of Witt--Burnside Rings of Finite-Rank Free Abelian Pro-p Groups},pdfauthor={LongJia Xue}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\op}{\mathrm{op}}

\title{Reducedness of Witt--Burnside Rings of Finite-Rank Free Abelian Pro-\texorpdfstring{$p$}{p} Groups}
\author{LongJia Xue}
\date{January 2027}

\begin{document}
\maketitle
\begin{abstract}
Let $p$ be a prime, $k$ a field of characteristic $p$, and
$G=\mathbb Z_p^d$ for an integer $d\geq 0$. We prove that the
Witt--Burnside ring $W_G(k)$ is reduced, without assuming $k$ perfect.
This answers in all finite ranks a question raised by L.~E.~Miller in
his 2011 preprint and revisited in the 2014 published version. Reducedness
was previously known in ranks $d=1$ (the classical $p$-typical case) and
$d=2$. Given a nonzero element $x$, the proof
selects a subgroup $U_0$ of minimal index among those with nonzero
$U_0$-coordinate, maximizing the exponent of the finite quotient
$G/U_0$ among such subgroups. For each positive integer $m$, an
elementary-divisor construction then produces a detecting subgroup
$H_m$ (depending on $m$) whose coordinate of $x^m$ is a nonzero power
of $x_{U_0}$. The argument takes place over an integral polynomial
ring before specialization to $k$.
\end{abstract}

\noindent\textit{Keywords:} Witt--Burnside rings, reduced rings, ghost components, pro-$p$ groups, Witt vectors.
\\[2pt]
\textit{2020 Mathematics Subject Classification:} 13F35, 20E18.

\section{Introduction}

The Witt--Burnside construction of Dress and Siebeneicher
\cite{DS} associates a functor $W_G$ on commutative rings to a
profinite group $G$. It recovers the ordinary $p$-typical Witt
functor when $G=\Zp$.

In \cite[\S~5, p.~1308]{Miller}, Miller asks whether $W_{\Zp^d}(k)$
is reduced for an arbitrary field $k$ of characteristic $p$.\footnote{The
first preprint version of \cite{Miller} (arXiv:1103.4644v1, 2011) already
states this expectation, writing that ``we suspect $\mathbf{W}_G(k)$ is
reduced for $G=\mathbf{Z}_p^d$'' for $d\geq2$, while noting that the
methods used there fail for $d>2$.} Miller's Theorem~5.17 in
\cite{Miller} proves reducedness in rank $d=2$ for every prime $p$ (the
case $d=1$ is classical $p$-typical Witt theory). The subgroup-poset
argument in that paper does not extend directly to higher rank, because
it relies on a uniqueness property of the rank-two subgroup lattice that
fails for $d\geq3$; see \cite[p.~1293 and Remark~5.16, p.~1314]{Miller}.
Miller records the status explicitly in \cite[Introduction]{MillerDihedral}:
``Whether or not $\mathbf{W}_{\mathbf{Z}_p^d}(k)$ is reduced for $d>2$
remains an open question.'' The same paper proves that for the non-abelian
pro-$2$ group $D_{2^\infty}$ and every field $k$ of characteristic $2$,
the ring $W_{D_{2^\infty}}(k)$ is \emph{not} reduced.
Miller and Steinhurst \cite{MS} use rank-two reducedness in
relating a quotient of the rank-two Witt--Burnside ring to a ring of
$p$-adic Lipschitz continuous functions, but do not address reducedness
for $d>2$. We give an affirmative answer in all finite ranks.

\begin{theorem}\label{thm:main}
For every prime $p$, every integer $d\geq0$, and every field $k$ of
characteristic $p$, the ring $W_{\Zp^d}(k)$ is reduced.
\end{theorem}

Our argument builds on the integral ghost-polynomial method of
\cite[Lemma~5.15 and Remark~5.16]{Miller} and the elementary-divisor
construction in \cite[Lemma~5.8]{Miller}. The new selection rule is to
first minimize the index exponent $r_U=\log_p[G:U]$ among nonzero
coordinates of $x$, and then, among the subgroups $U$ of index $p^r$
with $x_U\neq0$, maximize the exponent of the finite quotient group
$G/U$. Together with the detecting subgroup $H$ of \eqref{eq:H}, this
replaces both the level-then-size selection of
\cite[Lemma~5.10]{Miller} and the rank-two uniqueness property of
\cite[Lemma~5.9]{Miller}, whose failure for $d\geq3$ is explained in
\cite[Remark~5.16]{Miller}.

The proof is based on two elementary ingredients. First, a divisibility
argument for integral Witt--Burnside polynomials controls the lower
coordinates of a power. Second, a subgroup chosen using elementary
divisors eliminates all but one leading term of a suitable ghost
component. In particular, it is unnecessary to impose perfectness
on the field or to use any rank-two ordering of subgroups.

\section{Ghost polynomials and divisibility}

Fix $d\geq1$ and let $G=\Zp^d$, written additively.
For an open subgroup $U\leq G$, write
\[
 r_U=\log_p[G:U].
\]
Here $[G:U]$ is a power of $p$ because $G=\Zp^d$ is pro-$p$.
Every finite transitive continuous $G$-set is isomorphic to $G/U$
for a unique open subgroup $U$, since $G$ is abelian.
Consequently the underlying set of the Witt--Burnside ring
associated to a commutative ring $B$ is
\[
 W_G(B)=\prod_{U\leq_\op G} B ,
\]
where $U\leq_\op G$ means that $U$ is open; coordinates correspond to the finite transitive $G$-sets $G/U$.
The ring structure is the integral Witt--Burnside construction of
Dress and Siebeneicher \cite{DS}; see also
\cite[Section~2, Definition~2.5]{Miller}.

For an open subgroup $H$ its ghost component is the ring
homomorphism
\begin{equation}\label{eq:ghost}
 g_H:W_G(B)\longrightarrow B,\qquad
 g_H(X)=\sum_{U\supseteq H}p^{r_U}X_U^{p^{r_H-r_U}} .
\end{equation}
Indeed, the number of $G$-maps $G/H\to G/U$ is $[G:U]$ if
$H\subseteq U$, and is zero otherwise. The quotient of the
two orbit sizes is then $p^{r_H-r_U}$. This gives
\eqref{eq:ghost} from the usual Witt--Burnside polynomial.
Every such sum is finite because its subgroups $U$ correspond to
subgroups of the finite quotient $G/H$.

There are also only finitely many open subgroups of each bounded
index in $G$. In fact, if $r_U\leq n$, then $p^nG\subseteq U$,
since the finite group $G/U$ has order dividing $p^n$.
Thus $U$ is the inverse image of a subgroup of the finite group
$G/p^nG$.

We shall perform ghost computations over a polynomial ring over
$\mathbb Z$, using divisibility by powers of $p$ before passing to
characteristic $p$.

\begin{lemma}[Lower-coordinate divisibility]\label{lem:divisibility}
Let $B$ be a commutative ring with no $p$-torsion, and let
$X\in W_G(B)$ have $X_U=0$ whenever $r_U<r$, where $r\geq0$.
For an integer $m\geq1$, set $Z=X^m$, with the power taken in
the Witt--Burnside ring. Then
\begin{equation}\label{eq:lower}
 Z_H\in pB\qquad\text{whenever }r_H<mr.
\end{equation}
Moreover, if $r_H=mr$, then
\begin{equation}\label{eq:critical}
 g_H(X)^m\equiv p^{mr}Z_H\pmod{p^{mr+1}B}.
\end{equation}
\end{lemma}

\begin{proof}
Formula \eqref{eq:ghost} shows that $g_H(X)\in p^rB$
for every open subgroup $H$. Since the ghost components are
ring homomorphisms, we have
\[
 g_H(Z)=g_H(X)^m\in p^{mr}B.
\]
We prove \eqref{eq:lower} by induction on $s=r_H$ for $s<mr$.
For every strict overgroup $U\supsetneq H$ we have $r_U<s$,
so the induction hypothesis gives $Z_U\in pB$.
Put $e=s-r_U\geq1$. The corresponding term in the ghost polynomial
satisfies
\[
 p^{r_U} Z_U^{p^e}\in
 p^{r_U+p^e}B\subseteq p^{s+1}B,
\]
where the last inclusion follows from $p^e\geq e+1$.
For $s=0$ the set of strict overgroups is empty, and the
same conclusion holds. As $mr\geq s+1$, subtracting
all these strict-overgroup terms from $g_H(Z)$ gives
\[
 p^s Z_H\in p^{s+1}B.
\]
There is no $p$-torsion in $B$, so cancellation of $p^s$
implies $Z_H\in pB$. This completes the induction.

If $r_H=mr$, every strict overgroup has index exponent less
than $mr$, so \eqref{eq:lower} applies to it.
The same termwise divisibility estimate shows that its contribution
is zero modulo $p^{mr+1}B$. The remaining term in $g_H(Z)$ is
$p^{mr}Z_H$, establishing \eqref{eq:critical}.
\end{proof}

\section{Selecting a detecting coordinate}

Let $k$ be any field of characteristic $p$, and let
$x=(x_U)_U\in W_G(k)$ be nonzero. Choose the smallest
nonnegative integer $r$ such that $x_U\ne0$ for at least one
open subgroup $U$ of index $p^r$.

Among those subgroups of index $p^r$ with nonzero coordinate,
choose $U_0$ so that the exponent of the finite abelian group
$G/U_0$ is maximal. Write this exponent as $p^a$, with the
exponent of the trivial group taken to be $1$.
The choice is possible since there are only finitely many
subgroups of index $p^r$.

Every open subgroup $U$ has finite index in $G$, hence is closed.
Being closed and stable under integer multiplication, it is stable
under multiplication by $\Zp$ (the $p$-adic limit of integer scalars),
so $U$ is a $\Zp$-submodule. By the elementary divisor theorem for the discrete valuation ring
$\Zp$, there is a basis $e_1,\ldots,e_d$ of $G$ and a
nondecreasing sequence of nonnegative integers
$a_1,\ldots,a_d=a$ for which
\[
 U_0=\bigoplus_{i=1}^{d}p^{a_i}\Zp e_i,
 \qquad \sum_{i=1}^{d}a_i=r .
\]

Fix an integer $m\geq1$. Define the open subgroup
\begin{equation}\label{eq:H}
 H=\left(\bigoplus_{i=1}^{d-1}p^{a_i}\Zp e_i\right)
       \oplus p^{a+(m-1)r}\Zp e_d ,
\end{equation}
where the first direct sum is empty when $d=1$.
Then $H\subseteq U_0$ and
\begin{equation}\label{eq:H-properties}
 r_H=mr,\qquad H+p^aG=U_0.
\end{equation}
The first equality follows by summing the elementary divisor
exponents. For the second, adjoining $p^aG$ does not change the
first $d-1$ summands because $a_i\leq a$, and replaces the last
summand by $p^a\Zp e_d$.

We claim that $U_0$ is the only subgroup $U$ satisfying all three
conditions
\begin{equation}\label{eq:unique}
 r_U=r,\qquad H\subseteq U,\qquad x_U\ne0 .
\end{equation}
Indeed, by maximality of $a$, the exponent of $G/U$ divides $p^a$.
Therefore $p^aG\subseteq U$, and since $H\subseteq U$,
\eqref{eq:H-properties} gives $U_0\subseteq U$.
Both groups have index $p^r$, so $U=U_0$.
This is the detecting property of the subgroup \eqref{eq:H}.

\section{Proof of reducedness}

We now carry out the computation over an integral polynomial ring.
Let
\[
 B=\mathbb Z[t_U:\ U\leq_\op G,\ x_U\ne0]
\]
be a polynomial ring, and let $X\in W_G(B)$ have coordinates
\[
 X_U=\begin{cases}
 t_U,&x_U\ne0,\\
 0,&x_U=0.
 \end{cases}
\]
The specialization $\epsilon:B\to k$ given by $\epsilon(t_U)=x_U$
makes sense even with infinitely many variables because each
individual polynomial involves only finitely many of them.
By functoriality of the Witt--Burnside ring, the coordinatewise
map $W_G(B)\to W_G(k)$ induced by $\epsilon$ sends $X$ to $x$,
and sends $Z=X^m$ to $x^m$. The ring $B$ has no $p$-torsion.

For the subgroup $H$ in \eqref{eq:H}, its ghost component is
especially simple modulo $p^{r+1}B$. The coordinates of
smaller index exponent than $r$ are zero by the definition of $r$.
All terms in the ghost sum with larger index exponent are divisible
by $p^{r+1}$. Among the terms with index exponent equal to $r$,
condition \eqref{eq:unique} ensures that precisely one is nonzero.
Consequently,
\begin{equation}\label{eq:leading}
 g_H(X)\equiv p^r t_{U_0}^{p^{(m-1)r}}
                   \pmod{p^{r+1}B}.
\end{equation}
Writing $g_H(X)=p^r(t_{U_0}^{p^{(m-1)r}}+pb)$ for some $b\in B$
and taking its $m$-th power gives
\[
 g_H(X)^m\equiv
 p^{mr}t_{U_0}^{m p^{(m-1)r}}\pmod{p^{mr+1}B}.
\]
On the other hand, since $r_H=mr$, Lemma~\ref{lem:divisibility}
gives
\[
 g_H(X)^m\equiv p^{mr}Z_H\pmod{p^{mr+1}B}.
\]
Comparing the two congruences and cancelling $p^{mr}$
in the $p$-torsion-free ring $B$ gives
\[
 Z_H\equiv t_{U_0}^{m p^{(m-1)r}}\pmod{pB}.
\]

We finally apply the specialization $B\to k$. As $k$ has
characteristic $p$, the congruence becomes an equality
in $k$:
\begin{equation}\label{eq:answer}
 (x^m)_H=x_{U_0}^{m p^{(m-1)r}}\ne0 .
\end{equation}
The right-hand side is nonzero because $k$ is a field and
$x_{U_0}\ne0$.

Since $m$ was arbitrary, no nonzero element of $W_G(k)$ is
nilpotent. This proves Theorem~\ref{thm:main} for every $d\geq1$,
including $r=0$ and $p=2$. If $d=0$, the group $G=\Zp^0$ is
trivial. Its only transitive $G$-set is the one-point set, with
Witt polynomial the identity, so $W_G(k)=k$. This completes
the proof in all cases.

The entire argument uses the standard integral Witt--Burnside
construction, elementary divisors, and finite congruences in
a characteristic-zero polynomial ring. In particular, there is
no need to infer the ring laws from a ghost map in characteristic
$p$, where the ghost map generally loses information.

\section*{Formal verification and disclosure}
The mathematical proof has been formalized in Lean~4.36.0
against Mathlib, using the following two pinned revisions:
\begin{center}\small
\texttt{lean4: 611c117bfaf7b7ae1cfcf246ce6fba31e8f509e9}\\[1pt]
\texttt{mathlib4: fc4f59e577feb1a4956671bc04ac18aaaf8cd842}
\end{center}
The entry module
\texttt{MillerAllRanks.lean} constructs the Witt--Burnside ring $W_G$
on additive subgroups of $\Zp^d$ of index $p^r$ (proved equivalent to
open subgroups) using integral multivariable addition, multiplication,
and negation polynomials over $\mathbb Z$ whose ghost identities and
uniqueness are established in characteristic zero, and then specializes
to $k$; the ring laws are not inferred from a ghost map in characteristic
$p$. It proves \texttt{MillerActual.MillerReduced}, stating that every
nonzero element has nonzero $m$-th power for every integer $m\geq1$, and
provides \texttt{MillerActual.millerIsReduced}, an instance of the
Mathlib \texttt{IsReduced} class, with no hypotheses beyond $p$ prime,
$k$ a field, and $k$ of characteristic $p$. The formal proof constructs
the integral ghost polynomials and establishes the index and uniqueness
properties \eqref{eq:H-properties} and \eqref{eq:unique} through an
explicit $p$-adic functional construction of the detecting subgroup
that serves in place of the elementary-divisor normal form used above.
All four final declarations depend only on \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}; the sources use no
\texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or additional
axioms. The Lean source files, \texttt{lean-toolchain},
\texttt{lakefile.toml}, \texttt{lake-manifest.json}, and verification
logs are included in the accompanying Lean source folder of the
submission archive.

\medskip
\noindent\textbf{Disclosure.} AI systems assisted with proof discovery,
drafting, mathematical checking, formalization, compilation, and
preparation of the supporting materials. The mathematical argument and
the formal statement were reviewed, and the Lean modules were checked
by compilation. This manuscript has not been peer reviewed.

\end{document}